\documentclass[11pt,reqno]{amsart}
\usepackage{kiwi}
\newcommand{\kiwititle}[2]{\title[#1]{#2}\hypersetup{pdftitle={#2}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\declaration}[1]{\par\addvspace{\smallskipamount}%
  \noindent\textit{#1.}\enspace\ignorespaces}
\kiwirunningheads
\kiwititle{Meeting times and the symmetric Green operator}{Meeting times of nonreversible chains via the symmetric Green operator}
\kiwiauthor
\date{January 3, 2027}
\subjclass[2020]{Primary 60J27, 60J28}
\keywords{Meeting time, additive reversibilization, hitting time, electrical network}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\one}{\mathbf 1}
\begin{document}
\begin{abstract}
Two independent copies of a finite continuous-time chain can take much
longer to meet than either takes to hit a prescribed state. For a chain on $n$ states, let $H$ and $H_s$ be the
worst mean hitting times of the chain and its additive reversibilization.
We give two proofs of a linear comparison as conjectured by Aldous.
A weighted collision estimate gives a worst mean meeting time at most
$20H_s$. Applying the Dirichlet inequality to the mean meeting time
itself improves this bound to $3H_s/2$, hence to $3(n-1)H$.
\end{abstract}
\maketitle

\section{The comparison}
Let $Q$ be an irreducible generator on a set $V$ of size $n\ge2$,
with invariant probability $\pi$. For independent chains $X,Y$ with
generator $Q$ write
\[
 T_y=\inf\{t\ge0:X_t=y\},\qquad \tau=\inf\{t\ge0:X_t=Y_t\},
\]
\[
 H=\max_{x,y}\E_x T_y,\quad M=\max_{x,y}\E_{x,y}\tau .
\]
For the adjoint in $L^2(\pi)$ put $Q_s=(Q+Q^*)/2$, and write $H_s$
for $H$ computed with $Q_s$. The positive-rate graph of $Q_s$ is
connected. All these expectations are finite by irreducibility on a
finite space, applied also to the product chain.

\begin{theorem}\label{main}
For every such generator,
\[
 M\le 20H_s,\qquad H_s\le 2(n-1)H.
\]
In particular $M\le40(n-1)H$, and linear growth of the multiplier
in $n$ is necessary.
\end{theorem}

Aldous~\cite[Conjecture~1, p.~187]{Aldous} asked whether $M\le KnH$
for an absolute $K$ and reported a bound of order $n^3H$.
The theorem gives $K=40$. Section~5 reduces it to $3$.
For reversible chains $M\le H$
\cite[Proposition~14.5]{AF}. Aldous's Example~2 shows why
the factor $n$ enters in general.
On the directed cycle with jump rate one, $H=n-1$. The gap of the two
walkers jumps by $+1$ and $-1$ at rate one each. Its mean time to reach
zero from $j$ is $j(n-j)/2$, the solution of the second difference
equation with right side $-1$ and boundary values zero at $0,n$.
Thus $M=\lfloor n^2/4\rfloor/2$. Symmetrizing the individual chain
already incurs the right order of loss in this example.

\paragraph{Related work and chronology.}
On 10 December 2026 Zixuan He~\cite{He} announced
$M\le 4(8+\log 4)(n-1)H$. Zenodo removed the record on
18 December. Its description survives in DataCite, but I have not
seen the full proof. The description bounds the resistance between
$x$ and $y$ in the symmetrized network by
$(n-1)(\E_x T_y+\E_y T_x)$. As this resistance is the commute time
of the symmetrized walk, the announcement already gives the second
comparison in Theorem~\ref{main} with the same constant. It uses
round-trip occupation times and loop erasure. We use the same
occupation identity in Lemma~\ref{cut} and finish with voltage cuts.

The \href{https://raw.githubusercontent.com/aadrianvv/kiwi-math-slopdrop/1709a7f39bf91655de15653b8fe1a19fc40f443a/research/major-open-problems-2026-12-16/probability/aldous-1991-nonreversible-meeting-time-conjecture.md}{archive manuscript}
was pushed on 19 December and gives $M\le 20H_s$ and
$H_s\le8(n-1)H$. The constant $2$ in the latter bound entered
our formal proof on 30 December. We make no priority claim for the
conjecture. Section~4 uses a trace identity for weighted collisions.
He's description also uses resistance to control smoothing of the
original semigroup and gives an energy inequality for functions
vanishing on the product diagonal, with maximal resistance as constant.
Section~5 follows these two steps, applying an inequality with constant
$H_s/2$ to the mean meeting time. The first AI review supplied the
bound in Proposition~\ref{sharper} and its proof. Here we replace the
decay estimate in that proof by the Poisson equation for the mean.

For every finite irreducible chain, Loevseth~\cite[Theorem~3.1]{Loevseth}
bounds the mean coalescence time, hence $M$, by an integrated squared
distance between transition densities of the time-reversed chain. When $Q$ commutes with $Q^*$ this gives the maximal
commute time of $Q_s$ as an upper bound and thus $M\le 2H_s$.
For reversible chains Loevseth~\cite[Proposition~4.4]{Loevseth} gives
$M\le 3\tau_0/2$ in terms of Kemeny's constant $\tau_0$, and
Senge (\href{https://hexagonmath.org/abs/2612.11356}{Hexagon 2612.11356},
29 December 2026) reports $M\le1.495\tau_0$.
For discrete-time chains, without assuming reversibility, van Belle
and Klimovsky~\cite[Theorem~3.1]{vBK} express the mean meeting time
from stationary starts through the singular value decomposition
of the pair generator killed on the diagonal.

\section{A round trip across every level}
For distinct $x,y$ give the undirected edge $xy$ conductance
$c_{xy}=(\pi_x Q_{xy}+\pi_y Q_{yx})/2$. Write $c(A)$ for the sum over
edges leaving $A$. Stationarity implies that the stationary flow in
each direction across the cut equals $c(A)$.

\begin{lemma}\label{cut}
For $a\in A$ and $b\notin A$,
\[
 c(A)\big(\E_a T_b+\E_b T_a\big)\ge 1 .
\]
\end{lemma}
\begin{proof}
Start at $a$, run to $b$ and then back to $a$. Denote the duration by
$\sigma$ and the vector of mean occupation times by $m$. Applying the
generator identity up to $\sigma$ to each indicator gives $mQ=0$,
since the initial and final states coincide. Stopping first at
$\sigma\wedge t$ justifies this identity by bounded rates and
$\E\sigma<\infty$. Hence $m=(\E\sigma)\pi$. The expected number of
jumps from $A$ to its complement is
$\sum_{x\in A,y\notin A}m_xQ_{xy}=(\E\sigma)c(A)$ by integration of
the jump rates. There is at least one such jump. The strong Markov
property at $T_b$ gives the asserted duration.
\end{proof}

Set $S=-Q_s$ and let $h_y(x)=\E_x^s T_y$. The hitting equations and
$\pi S=0$ give
\begin{equation}\label{dir}
 Sh_y=\one-\one_{\{y\}}/\pi_y,\qquad h_y(y)=0 .
\end{equation}
For $a\ne b$, set $u=h_b-h_a$. Then
$\sum_{y\ne x} c_{xy}(u(x)-u(y))=\one_{\{a\}}(x)-\one_{\{b\}}(x)$.
By the maximum principle $u$ attains its maximum at $a$ and minimum
at $b$. Across any gap $\delta$ between consecutive distinct values
of $u$, let $A$ be the states above the gap. Summing over $A$ cancels
internal edges and gives
\[
 1=\sum_{x\in A,y\notin A} c_{xy}(u(x)-u(y))\ge\delta c(A).
\]
Lemma~\ref{cut} gives $\delta\le 2H$. There are at most $n-1$ gaps,
so $h_b(a)+h_a(b)=u(a)-u(b)\le2(n-1)H$, proving the second comparison.

\section{From a point mass to stationarity}
All inner products and norms below use $\pi$. On the mean-zero space
$L^2_0(\pi)$, $S$ is positive definite by connectedness. Let $G$ be its
inverse there, extended by zero on constants. Write $g_y=G(\one_{\{y\}}/\pi_y)$.
Equation~\eqref{dir} and uniqueness up to constants give
$h_y=g_y(y)-g_y$. Consequently
\begin{equation}\label{green}
 g_y(y)=\sum_x\pi_x h_y(x)\le H_s,\qquad
 \tr G=\sum_y\pi_y g_y(y)\le H_s .
\end{equation}
For a mean-zero $f$, evaluation at $y$ is $\langle f,Sg_y\rangle$.
Cauchy--Schwarz in the energy inner product and~\eqref{green} yield
\begin{equation}\label{eval}
 |f(y)|^2\le g_y(y)\langle f,Sf\rangle\le H_s\langle f,Sf\rangle.
\end{equation}

Write $D=-Q$ and $P_t=e^{-tD}$. From a point start $x$ the density
$f_t=P_t^*(\one_{\{x\}}/\pi_x)$ is nonnegative with mean one.
For $v(t)=\|f_t\|_2^2$, the skew part cancels in
$v'=-2\langle f_t,Sf_t\rangle$. Since $v\le\max_y f_t(y)$,
applying~\eqref{eval} to $f_t-1$ gives $v'\le-2(v-1)^2/H_s$.
Integrating the reciprocal of $v-1$ gives
$v(t)-1\le H_s/(2t)$ for $t>0$ (and zero is absorbing for this
difference). This removes the dependence on $\pi_x$.

Averaging~\eqref{eval} gives $\|f\|_2^2\le H_s\langle f,Sf\rangle$
on the mean-zero space. Thus $P_t$ and $P_t^*$ both contract there
by $e^{-t/H_s}$, by differentiating the squared norm. Starting this
estimate at $H_s$ gives
\begin{equation}\label{tv}
 \|P_{4H_s}(x,\cdot)-\pi\|_{\rm TV}
 \le \tfrac12\|f_{4H_s}-1\|_2
 \le e^{-3}/(2\sqrt2)<1/8 .
\end{equation}

\section{A trace bound for simultaneous collisions}
Start both walks independently in equilibrium. Weight time spent on
the diagonal by the reciprocal stationary mass,
\[
 Z_t=\one_{\{X_t=Y_t\}}/\pi_{X_t},\qquad L_T=\int_0^T Z_t\,dt .
\]
Then $\E Z_t=1$. Conditioning on the common state at time zero gives
\[
 \E[Z_0 Z_t]=\sum_{x,y}\frac{\pi_x}{\pi_y}P_t(x,y)^2
            =\|P_t\|_{\rm HS}^2 .
\]
Here the Hilbert--Schmidt norm uses the full space with orthonormal
basis $\one_{\{x\}}/\sqrt{\pi_x}$. The constants contribute exactly one.

On $L^2_0(\pi)$ define $C=\int_0^\infty P_tP_t^*\,dt$, which converges
by the contraction just proved. Differentiating the integrand and
integrating gives $DC+CD^*=I$. Multiply by $C$ and take traces to get
$2\tr(SC^2)=\tr C$. The Hilbert--Schmidt inequality for $S^{1/2}C$
and $S^{-1/2}$ now gives
\[
 (\tr C)^2\le\tr(SC^2)\tr G,\qquad
 \int_0^\infty(\E[Z_0Z_t]-1)\,dt=\tr C\le\tfrac12 H_s .
\]
The integrand is nonnegative because it is the squared norm on the
mean-zero space. By stationarity,
\[
 \E L_T^2=2\int_0^T(T-t)\E[Z_0Z_t]\,dt\le T^2+TH_s .
\]
Positive $L_T$ requires a meeting by time $T$. At $T=H_s$, Cauchy--Schwarz gives
$\Prb(L_T>0)\ge(\E L_T)^2/\E L_T^2\ge1/2$.

For arbitrary starts, the unconditional product law at $4H_s$ is
within $1/4$ of $\pi\otimes\pi$ in total variation by~\eqref{tv}.
Integrate the probability of a meeting in the next $H_s$ units
against these two laws. The chance of meeting by $5H_s$ is therefore
at least $1/4$. We have imposed no condition on earlier meetings.
The Markov property at successive block boundaries gives
$\Prb_{x,y}(\tau>5kH_s)\le(3/4)^k$. Summing the resulting tail bound
proves $M\le20H_s$ and completes Theorem~\ref{main}.

\section{A sharper comparison by killing on the diagonal}
\begin{proposition}\label{sharper}
For every generator in Theorem~\ref{main},
$M\le 3H_s/2\le 3(n-1)H$.
\end{proposition}
\begin{proof}
First suppose $f(y)=0$. Write $h=h_y$ from~\eqref{dir}. Expanding
the squares and cancelling the edges incident to $y$ gives
\[
 \langle f,Sf\rangle-\sum_{x\ne y}\pi_x\frac{(Sh)(x)}{h(x)}f(x)^2
 =\sum_{\{x,z\}\subset V\setminus\{y\}}
 c_{xz}h(x)h(z)\left(\frac{f(x)}{h(x)}-\frac{f(z)}{h(z)}\right)^2.
\]
Here $0<h(x)\le H_s$ and $(Sh)(x)=1$ off $y$, so
$\langle f,Sf\rangle\ge\|f\|_2^2/H_s$.

Set $w(x,y)=\E_{x,y}\tau$ and $A=Q\otimes I+I\otimes Q$.
The first-step equations give $-Aw=1$ off the diagonal, and $w=0$
on the diagonal, where the process is killed. In
$L^2(\pi\otimes\pi)$ we may therefore write
\[
 \|w\|_2\ge \langle w,1\rangle
 =\langle w,-Aw\rangle
 =\langle w,(S\otimes I+I\otimes S)w\rangle
 \ge 2\|w\|_2^2/H_s.
\]
The last step applies the preceding inequality to each row and each
column. In particular $\|w\|_2\le H_s/2$.

At time $s>0$ the unconditional pair has density of norm at most
$1+H_s/(2s)$ by the point-mass estimate in Section~3 and independence.
Dropping the survival indicator can only increase the expected
remaining time. Thus
\[
 w(x,y)\le s+\E_{x,y}w(X_s,Y_s)
 \le s+\left(1+\frac{H_s}{2s}\right)\frac{H_s}{2}.
\]
Take $s=H_s/2$.
\end{proof}

\section*{Declarations}
\declaration{Formal verification and availability}
The 48-module Lean replay for S0001 in~\cite{Archive} proves the
comparisons in Theorem~\ref{main} for maxima of the solutions
of the hitting equations for $Q$ and $Q_s$ and the meeting equations
for the product chain. It identifies the solutions for $Q$ and the
product chain with integrals of killed-semigroup survival functions
and checks the cycle lower bound for even $n$. Lean also verifies the sharper bound
$M\le 3H_s/2\le 3(n-1)H$ of Proposition~\ref{sharper}.
The formal argument uses finite Dirichlet inequalities, a heat estimate
and collision grids followed by a limit. The exposition here uses a
stopped round trip, point evaluation and continuous occupation integrals.
The combined package contains 54 Lean source files, including two replay tools.

\kiwideclarations{Archive}{Theorem~\ref{main} and the even-cycle lower bound}{OpenAI's GPT-6.3 Astra drafted and revised the manuscript. Anthropic's Claude reviewed three successive drafts.}

\end{document}